\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Uniqueness and accumulating blow-ups in the noisy integrate-and-fire equation},
  pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bl}{I_{\mathrm{bl}}}
\newcommand{\dd}{\,d}
\newcommand{\dc}{d^{\mathrm c}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\red}{\bar n}
\newcommand{\tu}{\widetilde u}
\title{Uniqueness and accumulating blow-ups\\
in the noisy integrate-and-fire equation}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
For the noisy integrate-and-fire equation with constant diffusion,
we prove that the random discharge approximation of Dou, Perthame,
Salort and Zhou has a unique limit in firing time for every
square-integrable initial probability density with finite second moment. In a larger class
of weak solutions, the initial density below threshold determines
both its subsequent evolution there and the physical time $T(r)$ at
cumulative firing $r$.

Strict deficits of mass near threshold determine when the clock resumes.
We construct bounded, compactly supported data for which infinitely
many distinct stops accumulate at a firing label $d>0$.
Their physical times decrease to zero, with $T(d+r)\asymp r^2$ as
$r\downarrow0$. To compare two evolutions through accumulating jumps,
we subtract cumulative mass from a moving ramp and integrate each
positive difference only to the right of its own front.
\end{abstract}

\tableofcontents

\section{Introduction}\label{intro}

Suppose that a population of neurons fires $r$ times per neuron on
average while physical time stands still. The feedback raises each
voltage by $br$. If the threshold is $V_F$, all the mass initially in
$[V_F-br,V_F)$ has reached threshold by the end of this translation.
As long as a neuron reset to $V_R$ cannot yet fire again, the balance
is particularly simple. The mass above threshold is the mass initially
in $[V_F-br,\infty)$ less $r$.

When this difference falls from a positive value to zero, the excess
mass is gone. The physical clock may still be stopped. For instance,
a density of $1/b$ along the next stretch of voltage supplies mass
at exactly the rate at which it is removed. We prove that physical
time can resume only if arbitrarily small further translations
would bring less mass to threshold than is needed to sustain the
firing. This criterion will allow us to prescribe the zeros during
one stop and to produce infinitely many more stops just after it.

\subsection{The two clocks}

Fix $a,b>0$ and $V_R<V_F$. In the random discharge model of
Dou, Perthame, Salort and Zhou \cite{DPSZ}, a neuron above threshold
fires at rate $\varepsilon^{-1}$. The voltage density on the line
satisfies
\begin{equation}\label{approx}
\begin{aligned}
 \partial_t p_\varepsilon+
 \partial_v\bigl[(-v+bN_\varepsilon)p_\varepsilon\bigr]
 &=a\partial_{vv}p_\varepsilon+N_\varepsilon\delta_{V_R}
    -\varepsilon^{-1}\ind_{\{v\ge V_F\}}p_\varepsilon,\\
 N_\varepsilon(t)&=\varepsilon^{-1}
    \int_{V_F}^{\infty}p_\varepsilon(t,v)\dd v .
\end{aligned}
\end{equation}
We take $p_\varepsilon(0)=n^0$, where
\begin{equation}\label{datahyp}
 n^0\ge0,\qquad \int_\R n^0\dd v=1,\qquad
 n^0\in L^2(\R),\qquad \int_\R v^2n^0(v)\dd v<\infty .
\end{equation}
The firing clock is $\tau_\varepsilon(t)=\int_0^t N_\varepsilon(s)\dd s$.
Write $T_\varepsilon$ for its inverse and $r$ for a value of the firing
clock. In this variable the density is $n_\varepsilon(r)=
p_\varepsilon(T_\varepsilon(r),\cdot)$. An increment $dr$ adds mass $dr$
at reset and removes the same mass with distribution
\[
 S_\varepsilon(r,dv)=
 \frac{\ind_{\{v\ge V_F\}}n_\varepsilon(r,v)\dd v}
 {\int_{V_F}^{\infty}n_\varepsilon(r,w)\dd w}
 \qquad\text{for a.e. }r.
\]

The rate $N_\varepsilon(0)$ may vanish \cite[Remark 2.1]{DPSZ}.
The change of time is still valid.
Indeed, fix $0<\varepsilon<1$ and keep the drift in \eqref{approx}
fixed. Omitting the reset source and killing everywhere at rate
$\varepsilon^{-1}$ gives a lower bound by a positive Gaussian
evolution with a factor $e^{-t/\varepsilon}$. Hence $N_\varepsilon(t)>0$
for $t>0$. The Gaussian integral formula for \eqref{approx} gives
continuity there, since the source and sink have bounded total mass
per unit time. Moreover, testing with $v^2$ and using
$N_\varepsilon\le\varepsilon^{-1}$ gives
$m_2'\le-m_2+C_\varepsilon$ for the second moment $m_2$.
Thus \cite[Proposition 3.2]{DPSZ} gives a common positive lower
bound for the firing in each interval $[k,k+1/4]$, $k=1,2,\ldots$.
It follows that $\tau_\varepsilon$ is unbounded. Changing variables
away from zero and then letting the lower endpoint tend to zero gives
$dT_\varepsilon=dr/N_\varepsilon(T_\varepsilon(r))$ with no atom
at zero, since $T_\varepsilon$ is continuous there.

We specify the properties of the limit in two stages. Call $(n,T,S)$
an \emph{admissible evolution} if the following conditions hold on
$0\le r<\infty$. The clock $T$ is continuous and nondecreasing with
$T(0)=0$. The probability densities $n(r)$ are narrowly continuous
in $r$, with locally bounded $L^2$ norms and second moments. The
probability kernel $S_r$ is supported on $[V_F,\infty)$ for almost
every $r$. With $\langle\cdot,\cdot\rangle$ denoting integration in
voltage, the balance law is
\begin{equation}\label{weak}
 d\langle n,\psi\rangle
 =\bigl(b\langle n,\psi'\rangle+\psi(V_R)-\langle S_r,\psi\rangle\bigr)\dd r
  +\langle n,a\psi''-v\psi'\rangle\dd T
\end{equation}
as an identity of measures for each $\psi\in C_c^\infty(\R)$. Finally,
\begin{equation}\label{comp}
 M(r)=\int_{V_F}^{\infty}n(r,v)\dd v,\qquad M\dd T=0 .
\end{equation}
The function $M$ is continuous since no $n(r)$ has an atom at $V_F$.
We call the components of $\bl=\{r:M(r)>0\}$ \emph{blow-up components}.
Each lies in a \emph{stop}, a maximal interval of positive length on
which $T$ is constant.

The second stage specifies the law of discharge during a blow-up.
For the approximation \eqref{approx} it is
\begin{equation}\label{rule}
 S_r(dv)=\frac{\ind_{\{v>V_F\}}n(r,v)\dd v}{M(r)}
 \quad\text{for a.e. }r\in\bl .
\end{equation}
Under \eqref{datahyp}, the compactness and identification results
of \cite[Theorems 2.2 and 2.3]{DPSZ} give subsequential limits
starting at $n^0$. Each is admissible and satisfies \eqref{rule}.
In their notation $Q=dT$, and \eqref{comp} and \eqref{rule} follow
from \cite[(5.7) and Proposition 5.4]{DPSZ}, respectively.

On the complement of $\bl$ there is no choice of discharge law.
For every admissible evolution,
\begin{equation}\label{zero}
 S_r=\delta_{V_F}\qquad\text{for a.e. }r\in\{M=0\}.
\end{equation}
To see this even at points outside the interior of $\{M=0\}$, take
$0\le\psi\in C_c^\infty((V_F,\infty))$. The continuous function
$\langle n,\psi\rangle$ has locally bounded variation and attains its
minimum at every zero of $M$. Its ordinary derivative therefore
vanishes almost everywhere on this set. In the absolutely continuous
part of \eqref{weak}, all terms there vanish except
$-\langle S_r,\psi\rangle$. A countable family of such tests covering
$(V_F,\infty)$ proves \eqref{zero}.

\subsection{Main results}

Collapse all voltages above threshold to the threshold itself, writing
\[
 \red(r,dv)=\ind_{\{v<V_F\}}n(r,v)\dd v+M(r)\delta_{V_F}(dv).
\]
This measure records all the information needed to determine the
future clock.

\begin{theorem}[Uniqueness and selection]\label{select}
Two admissible evolutions with the same $\red(0)$ have the same $T$
and $\red$ at every firing label. If in addition they have the same
$n^0$ and satisfy \eqref{rule}, then their densities agree at every label and
the two measures $S_r(dv)\dd r$ coincide.

For every datum satisfying \eqref{datahyp}, the whole family
in \eqref{approx} converges in firing time. On every $[0,B]$ with $0<B<\infty$,
$T_\varepsilon\to T$ uniformly and
$\langle n_\varepsilon,\psi\rangle\to\langle n,\psi\rangle$
uniformly for each $\psi\in C_b(\R)+L^2(\R)$. The measures
$dT_\varepsilon$ and $S_\varepsilon(r,dv)\dd r$ converge weakly to
$dT$ and $S_r(dv)\dd r$ against tests in $C([0,B])$ and
$C_b([0,B]\times\R)$, respectively.
\end{theorem}

Dou, Perthame, Salort and Zhou \cite[Proposition 6.1 and Remark 6.2]{DPSZ}
computed the transport on a blow-up component and observed that the
distribution of mass above threshold drops out of that calculation.
Theorem~\ref{select} shows that this loss of information persists
through every subsequent stop and restart. The difficulty raised
in \cite[\S7]{DPSZ} is that one may have to compare infinitely many
components before reaching even a small positive time. In the model
of Dou and Zhou \cite[Theorem 2.1]{DZ}, a diffusion coefficient
$a_0+a_1N$ with $a_1>0$ keeps the equation uniformly parabolic
after time dilation. Here diffusion ceases whenever the clock stops.

To measure distance from threshold in units of firing, put
\[
 x=\frac{V_F-v}{b},\qquad D=\frac{V_F-V_R}{b},\qquad
 f_r(x)=b\,n(r,V_F-bx),\qquad F_r(z)=\int_{-\infty}^z f_r(x)\dd x .
\]
Thus $x>0$ is the region below threshold and $F_r(0)=M(r)$. At
any label $p$ we may restart, using $n(p)$ as datum and
$T(p+r)-T(p)$ as clock. Admissibility is preserved by this operation.

\begin{theorem}[Duration of a stop]\label{duration}
For every admissible evolution and every $p\ge0$,
\begin{equation}\label{length}
 \sup\{r\ge0:T(p+r)=T(p)\}
 =\inf\{z\in(0,D):F_p(z)<z\},
 \qquad \inf\varnothing=\infty .
\end{equation}
\end{theorem}

At a finite endpoint $L$ of the restarted stop one has $F_p(L)=L$.
The strict inequality in \eqref{length} concerns labels just beyond
$L$. In their McKean--Vlasov model, Delarue, Inglis, Rubenthaler
and Tanr\'e \cite[Definition 2.2 and Proposition 2.7]{DIRT} used
a strict deficit to specify the physical jump. They also showed
that a mass lower bound up to the jump size forces deficits
arbitrarily close beyond it. For absorption at a boundary,
Hambly, Ledger and S{\o}jmark \cite[Proposition 1.2 and Remark 2.6]{HLS}
proved a lower bound on every jump by restarting the process.
The corresponding equality is the physical jump condition in the
supercooled Stefan problem \cite[(1.5)]{DNS}.

Dou, Tao, Xue and Zhou \cite[Proposition 2 and (2.20)]{DTXZ} use a
transport equation in which fired neurons return at the end of
the event. In \eqref{weak} they return throughout the stop. This
accounts for the cutoff $D$. Once reset mass travels the full
distance back to threshold during a stop, physical time never
advances again. We derive \eqref{length} directly from \eqref{weak}
and \eqref{comp}, starting at any label, even one with $M(p)>0$.

\begin{theorem}[Accumulation]\label{main}
Fix $0<d<\min\{1,D\}$ and a closed set $\mathcal K\subset[0,d]$
containing $0$ and $d$. There is a bounded probability density $n^0$
with compact support in $(-\infty,V_F]$ for which every admissible
evolution starting at $n^0$ satisfies
\[
 T^{-1}(\{0\})=[0,d],\qquad
 \{r\in[0,d]:M(r)=0\}=\mathcal K,\qquad
 T(d+r)\asymp r^2\quad(r\downarrow0).
\]
Moreover, there is a geometric sequence $r_j\downarrow0$ such that,
for all sufficiently large $j$,
\[
 [d+r_j,d+2r_j]\subset\bl,\qquad
 0<T(d+r_{j+1})<T(d+r_j).
\]
\end{theorem}

Here $\asymp$ means bounds from above and below by positive constant
multiples. Taking $\mathcal K=\{0,d\}$ gives one blow-up component
before $d$. To get infinitely many on the left as well, add the
points $d(1-2^{-j})$, $j\ge1$, to $\mathcal K$. All the components
on the left have physical time zero. Those exhibited on the right
belong to different stops.

This answers the question in \cite[\S7]{DPSZ} about infinitely many
components in a bounded interval of firing time. The accumulation
point is interior in firing time and initial in physical time.
Whether stops can accumulate at a strictly positive physical time
in this model remains open. In a Poissonian network, Sadun and
Taillefumier \cite[Theorem 3.2]{ST} constructed infinitely many
blow-ups whose widths in the transformed time are bounded away
from zero. Papadopoulos and Taillefumier \cite{PT} studied selection
by a buffer mechanism in that setting. Here the widths must tend
to zero since the firing labels remain bounded.

For the supercooled Stefan problem, Munoz \cite[Theorem 1.3]{Munoz}
proved local finiteness of the jump times in $(0,\infty)$.
At zero the situation is different. Blore, Flynn and Hambly
\cite[Remark 8.7]{BFH} and Blore and Hambly \cite[Remark 3.9]{BH}
gave transform criteria for jumps to accumulate there. The density
we obtain at $d$ satisfies the latter criterion when used as a
Stefan datum. With leakage and continuous reinjection we locate
whole firing intervals in distinct stops and bound the physical
clock on both sides at every small scale.

The proof of Theorem~\ref{duration} compares the freely diffusing
mass with the discharged mass at two nearby times. A single-time
version of this comparison gives Theorem~\ref{main}. The example
explains a difficulty with uniqueness. Immediately after $d$ there
need be no first jump to which a comparison could be continued.
In Sections~\ref{physical}--\ref{reset} we compare the cumulative
distributions across all jumps at once. The quantity $F_p(z)-z$
that describes a stop will reappear as the jump of the function
being compared. We cut off each positive difference at its own
front. An exponential weight then makes the flux lost at the
smaller front exceed the flux gained at the larger one. This excess
pays for the difference between the two reset histories.

\section{The first strict deficit}\label{deficit}

Restart at any label and write $f=f_0$, $F=F_0$ for the new data.
During a stop, every voltage moves at the same speed in firing time.
When physical time advances, leakage and diffusion intervene. The
following coordinate removes the drift in both regimes.

\subsection{Free propagation}

Set $c=V_F/b$, $\alpha=a/b^2$ and define
\begin{equation}\label{transform}
 H(r)=\int_0^r e^{T(z)}\dd z-c(e^{T(r)}-1),\qquad
 Y=e^{T(r)}x+H(r),\qquad q(t)=\alpha(e^{2t}-1).
\end{equation}
Let $\tu_r$ be the density in $Y$ and $\nu_r$ the image of $S_r$
under the voltage-to-$Y$ map. The threshold and reset are now at
$H(r)$ and $K(r)=H(r)+De^{T(r)}$, respectively. In particular,
$\supp\nu_r\subset(-\infty,H(r)]$ almost everywhere. Write $P_w$ for
convolution with a centered Gaussian of variance $w$, with $P_0$ the
identity. For $0\le l\le r$ we have
\begin{equation}\label{duh}
 \tu_r=P_{q(T(r))-q(T(l))}\tu_l+
 \int_l^r P_{q(T(r))-q(T(z))}\bigl(\delta_{K(z)}-\nu_z\bigr)\dd z .
\end{equation}

Indeed, in the $x$ coordinate the drift is $-dr+(c-x)dT$. Along
this drift, $d(e^T x)=-e^Tdr+ce^T dT=-dH$. The transformed diffusion
coefficient is $\alpha e^{2T}dT=\tfrac12 d(q\circ T)$. Thus
\eqref{weak} becomes
\begin{equation}\label{heat}
 d\langle\tu_r,\phi\rangle
 =\tfrac12\langle\tu_r,\phi''\rangle\dd(q\circ T)
   +\bigl(\phi(K(r))-\langle\nu_r,\phi\rangle\bigr)\dd r .
\end{equation}
For a smooth test in $Y$, the change of variables follows by the
continuous bounded variation product rule. Equivalently, one can
freeze the test at successive labels in a partition and pass to the
limit using narrow continuity. For $\phi(Y)=e^{i\omega Y}$, spatial
cutoffs can be removed by the moment bound on $n$ and dominated
convergence for the probability kernels. Solving the scalar equation
for each $\omega$ gives \eqref{duh}.

If $T(r)=0$, then $H(z)=z$ for $0\le z\le r$. At the terminal label,
every sink lies in $Y\le r$, whereas the resets fill $D<Y<D+r$
with density one. Restricting to $Y>r$ and taking the complementary
mass gives
\begin{equation}\label{post}
 f_r(x)=f(x+r)+\ind_{\{D-r<x<D\}}\quad(x>0),\qquad
 M(r)=F(r)-\min\{r,D\}.
\end{equation}
This is the transport calculation of \cite[Proposition 6.1]{DPSZ}
on an entire stop, including its internal zeros of $M$. The
nonnegativity of $M$ prevents the stop from extending past a strict
deficit. To rule out an earlier end, we need information from positive
physical times.

\subsection{Two observations of the free motion}

\begin{lemma}\label{strict}
Suppose $T(r)>0$ for every $r>0$. Then $M(0)=0$ and there are
arbitrarily small $z>0$ with $F(z)<z$.
\end{lemma}

\begin{proof}
Continuity and \eqref{comp} give $M(0)=0$. Fix
$0<t_0<\lim_{r\to\infty}T(r)$ and let
\[
 m(t)=\max\{r:T(r)=t\},\qquad h(t)=H(m(t)),\qquad 0\le t\le t_0 .
\]
The right endpoint $m(t)$ is right-continuous in $t$, with $m(0)=0$.
At this endpoint $M(m(t))=0$, since otherwise the stop would extend
farther. Thus all the mass lies to the right of $h(t)$, up to a null
set.

A test of the freely diffusing mass at time $t$ misses paths
that crossed the threshold earlier and returned. We retain a
second observation at $s<t$ to count some of those paths.
Let $B$ be a standard Brownian motion and put
$Z_v=h(v)+B_{q(v)}$. For $0<s<t\le t_0$,
\begin{equation}\label{two}
 m(t)\ge \E F\bigl(\max\{Z_s,Z_t\}\bigr).
\end{equation}
To prove this, write $\Pi_v$ for restriction to $(h(v),\infty)$.
Apply \eqref{duh} up to $m(s)$, restrict by $\Pi_s$, and then
propagate to $m(t)$ and restrict by $\Pi_t$. The restrictions leave
the actual densities unchanged. Omitting both sink terms increases
the measures, and the total contribution from resets is at most
$m(t)$. Consequently
\[
 1\le \bigl\|\Pi_t P_{q(t)-q(s)}\Pi_s P_{q(s)}f\bigr\|_1+m(t).
\]
For a starting point $x$, the free path is discarded if
$x+B_{q(v)}\le h(v)$ at either observation. Integrating in $x$ and
replacing $B$ by $-B$ gives \eqref{two}.

Suppose now that $F(z)\ge z$ for $0\le z\le z_0$, where $z_0>0$.
Then $F(z)\ge z-(z-z_0)_+$ on the whole line. We choose two times
so close that the intervening firing is negligible compared with
the Brownian increment. Fix $A_0>0$ and put $k=A_0\delta^2$ for
small $\delta>0$. Since
\[
 \int_{\delta/2}^{\delta}\bigl(m(t)-m(t-k)\bigr)\dd t
 \le k m(\delta),
\]
some $t\in[\delta/2,\delta]$ and $s=t-k>0$ satisfy
$m(t)-m(s)\le 2A_0\delta m(\delta)=o(\delta)$.
Both $h(s)$ and $h(t)$ are at least $m(s)-C\delta$ by
\eqref{transform}, with $C$ independent of $A_0$. Hence
\begin{align*}
 \E\max\{Z_s,Z_t\}
 &\ge m(s)-C\delta+\E(B_{q(t)}-B_{q(s)})_+\\
 &\ge m(t)+\bigl(\sqrt{\alpha A_0/\pi}-C\bigr)\delta-o(\delta).
\end{align*}
Here $q(t)-q(s)\ge2\alpha k$. Both means tend to zero and the
variances are $O(\delta)$, so the expected excess of the maximum
over $z_0$ is $O(e^{-\gamma/\delta})$ for some $\gamma>0$.
Choosing $A_0$ large and then $\delta$ small contradicts \eqref{two}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{duration}]
Restart at $p$ and denote the two sides of \eqref{length} by $\ell$
and $L$. By \eqref{post}, no $z\in(0,D)$ with $F(z)<z$ can lie
in the initial level set, so $\ell\le L$. If $\ell<\infty$, the
clock restarted at $\ell$ satisfies Lemma~\ref{strict}. In particular
$M(\ell)=0$. If $\ell\ge D$, the reset term in \eqref{post} alone
gives $F_\ell(x)\ge x$ for $0<x<D$, a contradiction. If $\ell<D$,
then $F(\ell)=\ell$ and
\[
 F_\ell(x)=F(\ell+x)-\ell,\qquad 0<x<D-\ell .
\]
The strict deficits arbitrarily close to zero for $F_\ell$ give
$L\le\ell$.
\end{proof}

For example, when $D\le1$, take density one on $(0,D)$ in the $x$
coordinate and place the remaining mass, if any, uniformly on
$(D,D+1)$. Then $T\equiv0$ although $M=0$ throughout $[0,D]$.
When $D>1$, the physical lifespan $\lim_{r\to\infty}T(r)$ is infinite
for the random discharge limit by \cite[Theorem 6.4]{DPSZ}. The
accumulation constructed next occurs in both parameter ranges.

\section{Blow-ups on a geometric sequence of scales}\label{scales}

The construction separates two effects. The initial profile on
$[0,d]$ prescribes the zeros of $M$ during the first stop. Just
beyond $d$, alternating intervals of low and high density force the
clock to advance and then stop again. We first estimate how far it
must advance.

\subsection{A bound at a single label}

Restart with $M(0)=0$ and $T(r)>0$ for $r>0$. Denote the restarted
distribution function by $G$ and set
\[
 \sigma(r)=\sqrt{q(T(r))},\qquad
 B(r)=\E G\bigl(H(r)+\sigma(r)Z\bigr),\qquad Z\sim N(0,1).
\]
Thus $B(r)$ is the mass that would be above threshold under free
propagation to label $r$ with the given clock.

\begin{lemma}\label{sandwich}
For all sufficiently small $r>0$,
\begin{equation}\label{sand}
 B(r)-r\le M(r)\le B(r)-\tfrac38r .
\end{equation}
If, in addition, $G$ is $9$-Lipschitz and
$G(x)\ge\min\{x_+,\eta\}/8$ for some $\eta>0$, then for all
sufficiently small $r>0$,
\begin{equation}\label{sigmas}
 \sigma(r)\le32r,\qquad
 G(r)\le r/4\ \Longrightarrow\ \sigma(r)\ge r/80 .
\end{equation}
\end{lemma}

\begin{proof}
Evaluate \eqref{duh} on $Y\le H(r)$. The sinks remove at most $r$,
giving the lower bound in \eqref{sand}. Put $t=T(r)$. As $r\downarrow0$,
the reset points $K(z)$, $0\le z\le r$, stay at distance at least
$D/2$ to the right of $H(r)$. Their total contribution is $o(r)$.
A sink at label $z$ starts at or to the left of $H(z)$, and
\[
 H(r)-H(z)\ge-C(t-T(z)),\qquad
 q(t)-q(T(z))\ge2\alpha(t-T(z)).
\]
For positive variance at least a fraction $1/2-C\sqrt t$ of this
sink reaches $Y\le H(r)$. For zero variance the fraction is one,
since then $H(r)-H(z)=e^t(r-z)$. This proves the upper bound.

By \eqref{transform}, $|H(r)-r|\le C t\le C'\sigma(r)^2$ near zero.
The lower bound on $G$ gives
\[
 \liminf_{r\downarrow0}\frac{B(r)}{\sigma(r)}
 \ge \frac18\E Z_+=\frac{1}{8\sqrt{2\pi}}>\frac1{32}.
\]
Indeed one may replace $H(r)$ by $-C'\sigma(r)^2$ in the lower
bound and apply Fatou's lemma. At any label where $M(r)=0$,
\eqref{sand} gives $B(r)\le r$. Elsewhere $\sigma$ has the same
value as at the left endpoint of the blow-up component containing
$r$. This proves the first bound in \eqref{sigmas}.

For the second, Lipschitz continuity gives
$B(r)\le G(r)+9\bigl(C'\sigma(r)^2+\sigma(r)\E|Z|\bigr)
\le G(r)+10\sigma(r)$ for small $r$. Since $B(r)\ge3r/8$ by
\eqref{sand}, a deficit $G(r)\le r/4$ forces $\sigma(r)\ge r/80$.
\end{proof}

\subsection{Prescribing the initial density}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose $0<\eta<\min\{1-d,D-d\}$. Set
\[
 \theta=2^{-14},\qquad r_1=\eta/16,\qquad r_{j+1}=\theta r_j,
 \qquad R(z)=\max\{0,\min\{z,1\}\}.
\]
For $0\le u\le\eta$ put
\begin{equation}\label{ramps}
 g(u)=\frac{u}{8}+4\sum_{j\ge1} r_j R(2u/r_j-1).
\end{equation}
The $j$th term adds mass $4r_j$ on the interval $(r_j/2,r_j)$.
These intervals are disjoint, so $1/8\le g'\le 1/8+8$ almost
everywhere. Integrating the sum of the nonnegative derivatives recovers
$g$, so $g$ is absolutely continuous. Moreover
$g(\eta)\le\eta/8+4r_1/(1-\theta)<\eta$.

Define the initial distribution function in the $x$ coordinate by
\begin{equation}\label{data}
 F(x)=
 \begin{cases}
  0,&x\le0,\\
  x+\tfrac12\dist(x,\mathcal K),&0\le x\le d,\\
  d+g(x-d),&d\le x\le d+\eta .
 \end{cases}
\end{equation}
Extend $F$ linearly to value one at $d+\eta+1$ and keep it constant
thereafter. The distance function is $1$-Lipschitz and vanishes
at both endpoints. Thus $F$ is nondecreasing and Lipschitz, and
$n^0(v)=b^{-1}F'((V_F-v)/b)$ has the required properties.

Just before the $j$th interval of high density, take $s_j=r_j/4$.
Only the smaller intervals contribute to $g(s_j)$, so
\begin{equation}\label{dips}
 g(s_j)=\frac{s_j}{8}+\frac{4\theta r_j}{1-\theta}<\frac{s_j}{4},
 \qquad g(r_j)\ge \left(4+\frac18\right)r_j .
\end{equation}
Hence the infimum in \eqref{length} is $d$. By \eqref{post},
$M(r)=\tfrac12\dist(r,\mathcal K)$ for $0\le r\le d$. At label
$d$ the reset contribution starts at $D-d>\eta$, so the restarted
distribution $G=F_d$ agrees with $g$ on $[0,\eta]$. On the rest
of the positive half-line its density is at most two. This proves
both hypotheses on $G$ in Lemma~\ref{sandwich}.

For the remainder of the proof, use the restarted notation, so
$T(r)$ denotes the original $T(d+r)$. By monotonicity, \eqref{sigmas} and \eqref{dips},
\begin{equation}\label{quadratic}
 \frac{r_j}{320}\le\sigma(s_j)\le\sigma(r_j)\le32r_j
 \qquad\text{for all sufficiently large }j .
\end{equation}
The choice $32\theta<1/320$ implies $T(r_{j+1})<T(r_j)$.
For $r_{j+1}\le r\le r_j$ we also have
$\theta r/320\le\sigma(r)\le32r$. Since $q(t)\sim2\alpha t$ at
zero, this yields $T(r)\asymp r^2$ on the whole interval near zero.

It remains to check that firing at $r_j$ actually belongs to a
blow-up. We have $H(r_j)=r_j+O(r_j^2)$. Keeping just the event
$Z\ge0$ in $B(r_j)$ and using \eqref{sand} gives
\[
 M(r_j)\ge\tfrac12G(H(r_j))-r_j
 \ge \tfrac{17}{16}r_j-O(r_j^2)>r_j
\]
for large $j$. At a restart from this label the cumulative mass
already exceeds $r_j$ at zero. By \eqref{length} the clock stays
constant for at least the next $r_j$ labels, and \eqref{post}
gives $M(r_j+z)\ge M(r_j)-z>0$ for $0\le z\le r_j$.
Restoring the label $d$ proves the assertion.
\end{proof}

\medskip
\noindent\emph{The restarted density as a Stefan datum.}
Mustapha and Shkolnikov \cite[Proposition 1.6]{MS} used densities
alternating on geometric intervals to prove uniqueness on a fixed
time interval when the higher value is sufficiently close to one.
Here the higher value is $65/8$. To see the effect of these peaks
in the Stefan problem without reset, let $\gamma=G'$ and
$\lambda_j=1/r_j$. Since $\gamma\ge8$ on $(r_j/2,r_j)$,
\[
 \lambda_j\int_0^\infty(1-\gamma(x))e^{-\lambda_jx}\dd x
 \le 1-8(e^{-1/2}-e^{-1})<0 .
\]
For each $t>0$ this upper bound is eventually smaller than
$-\|\gamma\|_\infty e^{-\lambda_j^2t/2}$. Also
$\inf\{x>0:x-G(x)>0\}=0$ by \eqref{dips}. Thus
\cite[Remark 3.9]{BH} predicts positive jump times decreasing to
zero without a jump at zero for that problem. The estimate
\eqref{quadratic} locates the stops in our equation using only the
mass excesses and deficits in \eqref{dips} and the bounds of
Lemma~\ref{sandwich}.

\section{The cumulative mass at a moving threshold}\label{physical}

We turn to uniqueness. Theorem~\ref{duration} determines the initial
stop, and \eqref{post} determines $\red$ throughout it. If the stop
ends, $M$ vanishes at its endpoint and the entire density is known
there. Thus the local problem begins with a common density and
$T(r)>0$ for every $r>0$. Throughout this section and the next two
we work from such a restart.

\subsection{The two endpoints of a level set}

On $[0,t_0]$, with $t_0$ strictly below the physical lifespan,
use $m(t)$ and $h(t)$ from Lemma~\ref{strict}. For $t>0$,
\[
 T^{-1}(\{t\})=[m(t-),m(t)],\qquad h(t-)=H(m(t-)).
\]
This follows from continuity and monotonicity of $T$. Thus a stop
becomes a jump of $m$. The density observed just after the jump is
\[
 u(t,y)=\tu_{m(t)}(y),\qquad \supp u(t,\cdot)\subset[h(t),\infty).
\]
Here and below support refers to the associated measure. The support
condition follows from $M(m(t))=0$. The left limit as a measure is
$\tu_{m(t-)}$, since the density in firing time is narrowly continuous.
In particular $u$ is right-continuous with left limits in this sense.

The map $T$ sends Lebesgue measure on $[0,m(t_0)]$ to $dm$ on
$[0,t_0]$, as can be checked on initial intervals. Hence
\begin{equation}\label{physicalcoord}
 h(t)=\int_{(0,t]} e^s\dd m(s)-c(e^t-1),\qquad A(t)=\alpha e^{2t}.
\end{equation}
For two evolutions use subscripts $1,2$ and write
$\Delta h=h_1-h_2$, $\Delta m=m_1-m_2$. Integration by parts gives
\begin{equation}\label{rel}
 \Delta m(t)=e^{-t}\Delta h(t)+\int_0^t e^{-s}\Delta h(s)\dd s .
\end{equation}
Thus the distance between the fronts controls the difference in
cumulative firing.

Fix $0<R<D/5$. Since $m(0)=0$, we can choose $0<t_0\le1$ so small
that for both evolutions
\begin{equation}\label{separate}
 |H(r)|<R/8,\qquad K(r)>3R,\qquad
 0\le r\le m(t_0)<\min\{1,D/2\}.
\end{equation}
We first work in $J=(-R,5R/2)$, away from reset. For a smooth compactly
supported test on the line, \eqref{heat} becomes
\begin{equation}\label{pushed}
\begin{aligned}
 \langle u(t)-u(0),\phi\rangle
 &=\int_0^t A(s)\langle u(s),\phi''\rangle\dd s\\
 &\quad+\int_0^{m(t)}
       \bigl(\phi(K(r))-\langle\nu_r,\phi\rangle\bigr)\dd r .
\end{aligned}
\end{equation}
Indeed $T$ sends $dT$ to Lebesgue measure. The nontrivial level sets
are countably many and have zero $dT$-measure. In the last integral,
each such level set contributes its full length as a time atom to
both the source and the sink. Off these level sets $M=0$, so
\eqref{zero} places the sink at the threshold almost everywhere.

\subsection{Cancellation and the sign of a jump}

Write $\dc$ for the nonatomic part of a time differential, including
its singular continuous part. The cumulative distribution
$U(t,y)=\int_{-\infty}^y u(t,z)\dd z$ loses one unit per unit of
continuous firing at each $y$ to the right of the threshold in $J$.
A linear function of slope $e^{-t}$ loses just as much when its
left endpoint advances by $e^t\dc m$. This suggests setting
\begin{equation}\label{defV}
 V(t,y)=e^{-t}(y-h(t))_+-U(t,y).
\end{equation}
The function $V$ vanishes on $y\le h(t)$. On the other side it can
have either sign.

\begin{lemma}\label{jump}
In spatial distributions on $J$,
\begin{align}
 \dc V
 &=\bigl(A V_{yy}-A e^{-t}\delta_{h(t)}+G_h\bigr)dt
   =\bigl(-A u_y+G_h\bigr)dt,\label{Veq}\\
 G_h(t,y)&=\ind_{\{y>h(t)\}}\bigl(c-e^{-t}(y-h(t))\bigr).\notag
\end{align}
At a jump time $s$ put $p=m(s-)$, $\ell=m(s)-p$, $h_-=h(s-)$
and $h_+=h(s)$. The increment $J_s=V(s)-V(s-)$ vanishes in $J$
outside $[h_-,h_+]$. On this interval,
\begin{equation}\label{jumpmass}
 J_s(h_-+e^s z)=M(p+z)=F_p(z)-z,\qquad 0\le z\le\ell .
\end{equation}
In particular $0\le J_s\le\ell$ on $J$.
\end{lemma}

\begin{proof}
For $\phi\in C_c^\infty(J)$, test \eqref{pushed} against
$\Psi(z)=\int_z^\infty\phi(y)\dd y$. One may cut off $\Psi$ at the
far left and pass to the limit by bounded convergence. This fixes
the constant in the spatial primitive and gives
\[
 \dc U=A u_y\dd t-\ind_{\{y>h(t)\}}\dc m .
\]
The continuous differential of the first term in \eqref{defV} is
$G_h\dd t-\ind_{\{y>h(t)\}}\dc m$ by \eqref{physicalcoord}.
The chain rule here follows, for example, by pairing the translated
ramp with a smooth test, which gives a smooth function of its
translation. Subtraction proves \eqref{Veq}.

During the stop $[p,p+\ell]$, $H(p+z)=h_-+e^s z$.
In particular $h_+-h_-=e^s\ell$. At both endpoints the mass above
threshold vanishes, and $\ell<D$ by \eqref{separate}. Applying
\eqref{post} at $p$ gives
\[
 U(s-,h_-+e^s z)=F_p(z)=z+M(p+z),\qquad F_p(\ell)=\ell .
\]
The old $V$ there equals $-M(p+z)$ and the new $V$ is zero.
Since $F_p(z)\le\ell$, this proves the asserted bounds. Below $h_-$
both functions vanish. Above $h_+$ in $J$ all the sinks and none of
the resets enter the primitive, so $U$ and the ramp both decrease
by $\ell$.
\end{proof}

\subsection{The trace needed for comparison}

The jump formula uses only cumulative masses. For the continuous
part of the comparison we will need the value of $u$ at the threshold,
but only for Lebesgue-almost every physical time.

\begin{lemma}\label{trace}
For every interval $I$ compactly contained in $J$,
$u\in L^2(0,t_0;H^1(I))$. For almost every $t$ the continuous
spatial representative satisfies $u(t,h(t))=0$.
\end{lemma}

\begin{proof}
In $J$, \eqref{pushed} reads $du=A u_{yy}\dd t-d\mu$, where $\mu$
is a nonnegative measure obtained by pushing $\nu_r(dy)\dd r$ forward under
$(r,y)\mapsto(T(r),y)$ restricted to this region. Choose
$\zeta\in C_c^\infty(J)$ equal to one on $I$. Convolve in space
with a nonnegative smooth mollifier of small radius $\epsilon$.
On $\supp\zeta$ the convolved equation gives a right-continuous
$L^2$-valued function $u^\epsilon$ of bounded variation. Indeed
the convolved diffusion term is integrable there and the convolved
sink has finite variation in $L^2$.

In the continuous differential of
$\tfrac12\int\zeta^2(u^\epsilon)^2$, the sink contributes a
nonpositive measure. At each jump,
$0\le u^\epsilon(s)\le u^\epsilon(s-)$ on $\supp\zeta$, so the
actual energy increment is also nonpositive. Integrating the
diffusion term by parts and applying Young's inequality gives
\[
 \int_0^{t_0}\!\!\int A\zeta^2|u_y^\epsilon|^2\dd y\dd t
 \le \|\zeta u^\epsilon(0)\|_2^2+
     4\int_0^{t_0}\!\!\int A|\zeta'|^2|u^\epsilon|^2\dd y\dd t .
\]
Since $\|\tu_r\|_2^2=e^{-T(r)}\|f_r\|_2^2$, the right side is
uniformly bounded by the local $L^2$ bound in firing time.
Weak compactness proves the first assertion. Take
$I=(-R/2,R/2)$, which contains every $h(t)$ by \eqref{separate}.
For almost every $t$ the Sobolev representative is continuous on
$I$ and vanishes to the left of $h(t)$, giving the asserted trace.
\end{proof}

Consequently $V$ has bounded variation in $L^2(I)$. Indeed the
nonatomic part in \eqref{Veq} has an $L^2$ density in space and
time, and $\sum_s\|J_s\|_{L^2(I)}\le |I|^{1/2}m(t_0)$. Integrating
these terms recovers the representative \eqref{defV} at every time.
To see this, the distribution functions of the label densities in
$Y$ vary continuously on compact spatial intervals in the uniform
norm, by narrow continuity and the uniform $L^2$ bound. Composing
with $m$ therefore gives the right-continuous representative and
its left limits.

\section{Comparison across jumps}\label{comparison}

For $(i,j)=(1,2),(2,1)$ write
$w_i=V_i-V_j$, $p_i=(w_i)_+$ and $w=w_1$. Above both fronts
$p_1+p_2=|w|$. Between the fronts there is a reason to count only
one of these positive parts. When $h_i$ jumps, $V_i$ can increase only
on the interval it sweeps out. That interval ends at the new $h_i$. We therefore count $p_i$ only to the right of
$h_i$. A jump of the other front can only decrease $p_i$ there.

For the Stefan problem, Blore and Hambly \cite[Theorem 1.1]{BHstab}
obtain quantitative stability under a strict subcriticality condition
near zero and a transversality condition at interior contacts during
jumps. Here we seek uniqueness for identical data. The choice of
cutoff allows the mass excess to vanish on an arbitrary closed set
inside a jump.

Choose a smooth cutoff $0\le\xi\le1$ equal to one on $[-R/2,R]$
and supported in $(-3R/4,2R)$. For $\lambda\ge1$ set
\begin{equation}\label{energy}
 \chi(y)=e^{-\lambda y}\xi(y),\qquad
 E(t)=\sum_{i=1}^2\int_{h_i(t)}^\infty \chi(y)p_i(t,y)\dd y .
\end{equation}
The decreasing exponential assigns more weight to the smaller
front. We will see that the resulting difference of weights controls
the distance between the fronts.

\begin{proposition}\label{diss}
There exist $k>0$ and $\lambda_0\ge1$ such that for each
$\lambda\ge\lambda_0$, on taking $t_0$ small enough that
\eqref{separate} holds and
\begin{equation}\label{smallh}
 |h_i(t)|\le 1/\lambda\qquad (0\le t\le t_0,\ i=1,2),
\end{equation}
we have for $0\le t\le t_0$
\begin{equation}\label{dissineq}
 E(t)+k\lambda\int_0^t|\Delta h(s)|\dd s
 \le C_\lambda\int_0^t\left(E(s)+
                \int_R^{2R}|w(s,y)|\dd y\right)\dd s .
\end{equation}
\end{proposition}

\begin{proof}
We first regularize the two moving lower limits. Take a smooth
nondecreasing $\eta$ equal to zero on $(-\infty,1]$ and to one
on $[2,\infty)$. Write
\[
 \eta_\delta(z)=\eta(z/\delta),\quad
 \eta_i(s,y)=\eta_\delta(y-h_i(s)),\quad
 E_\delta(s)=\sum_i\int_\R\chi\eta_i p_i\dd y .
\]
Primes on spatial weights denote $y$-derivatives. All weights are
supported, after multiplication by $\chi$, in a fixed compact
subinterval of $J$.

\medskip
\noindent\emph{The time differential.}
At a jump time $s$, the factor $\eta_i$ can only decrease. Wherever
$\chi(y)\eta_i(s,y)>0$, the increment of $V_i$ is zero by
Lemma~\ref{jump}, and that of $V_j$ is nonnegative. Thus each
integral has a nonpositive increment, even at simultaneous jumps.

For the continuous part, approximate $z_+$ by smooth convex
functions $\beta(z)$ vanishing for $z\le0$, with
$0\le\beta'\le1$ and bounded $\beta''$ for each approximation.
The jump argument still applies. On the fixed compact interval the
functional
\[
 (z,h)\longmapsto\int\chi(y)\eta_\delta(y-h)\beta(z(y))\dd y
\]
is continuously differentiable on $L^2\times\R$. Apply the chain
rule for paths of bounded variation to $(w_i,h_i)$, retaining the
exact increments at jumps. For completeness, subtract all but
finitely many jumps from the path and use the continuous chain rule
between the retained jumps. These paths converge uniformly since
the jump norms are summable. The continuous integrals converge
against the fixed nonatomic differential, and the jump series
converge by domination by a constant times the jump norms.

The moving weight contributes
\[
 -\left(\int\chi\eta_i'\beta(w_i)\dd y\right)\dc h_i
 \ \le\ c_+e^s\left(\int\chi\eta_i'\beta(w_i)\dd y\right)ds ,
\]
since $\dc h_i=e^s\dc m_i-ce^s ds$ and $\dc m_i\ge0$. In particular, a singular continuous
part of $dm_i$ gives a nonpositive contribution.

For almost every $s$, $w_i$ is locally in $H^1(J)$ and $(w_i)_{yy}$
is the sum of a locally square-integrable function and two point
masses. The spatial chain rule gives
\[
 \big\langle(w_i)_{yy},\chi\eta_i\beta'(w_i)\big\rangle
 =\int(\chi\eta_i)''\beta(w_i)\dd y
   -\int\chi\eta_i\beta''(w_i)|(w_i)_y|^2\dd y .
\]
Indeed the pairing equals
$-\int (w_i)_y\partial_y(\chi\eta_i\beta'(w_i))\dd y$ by $H^1$
duality. Expanding and integrating the term in
$\partial_y\beta(w_i)$ by parts gives the identity. The continuous
representatives give the values at the atoms. In \eqref{Veq} the explicit atom at
$h_i$ has zero multiplier. The one at $h_j$ is bounded above using
$\beta'\le1$. Dropping the nonpositive term, passing to the positive
part at fixed $\delta$, and using $E_\delta(0)=0$ now gives
\begin{align}
 E_\delta(t)\le\sum_i\int_0^t\bigg[
 &A\int(\chi\eta_i)''p_i\dd y+
    c_+e^s\int\chi\eta_i'p_i\dd y \notag\\
 &+Ae^{-s}\chi(h_j)\eta_\delta(h_j-h_i)
    +\int\chi\eta_i|G_{h_i}-G_{h_j}|\dd y\bigg]\dd s .
 \label{raw}
\end{align}

\medskip
\noindent\emph{The flux at the smaller front.}
We integrate just one of the two derivatives of the moving cutoff
by parts. This keeps the spatial derivative of the positive part
in the boundary term.
\begin{equation}\label{parts}
 \int(\chi\eta_i)''p_i\dd y
 =\int\chi''\eta_i p_i\dd y+\int\chi'\eta_i'p_i\dd y
   -\int\chi\eta_i'(p_i)_y\dd y .
\end{equation}
On the support of $\eta_i'$ we have $\chi'=-\lambda\chi$ for small
$\delta$. Take $\lambda$ large enough that $A(s)\lambda\ge c_+e^s$.
Then the middle term, multiplied by $A$, absorbs the cost of moving
the cutoff in \eqref{raw}.

For the last term, on $y>h_i$ we have almost everywhere
\begin{equation}\label{sign}
 (p_i)_y=\ind_{\{w_i>0\}}
       \bigl(e^{-s}\ind_{\{y<h_j\}}+u_j-u_i\bigr).
\end{equation}
Fix a time $s$ at which Lemma~\ref{trace} applies. If $h_i<h_j$,
then $V_j$ vanishes between the fronts. For $0<z<h_j-h_i$ the
zero trace of $u_i$ gives
\[
 w_i(s,h_i+z)=e^{-s}z-\int_0^z u_i(s,h_i+x)\dd x
 \ge e^{-s}z-\tfrac23z^{3/2}\|(u_i)_y(s,\cdot)\|_{L^2(-R/2,R/2)} .
\]
Indeed, Cauchy--Schwarz bounds the integrand by $\sqrt{x}$ times
the displayed norm. Thus $w_i>0$ just to the right of $h_i$.
The first term in \eqref{sign}, averaged against the
unit mass $\eta_i'$, contributes $-e^{-s}\chi(h_i)$ to the last
term of \eqref{parts} in the limit. If $h_i\ge h_j$ this first term
is zero throughout the averaging interval.

This limit can be taken in time without a uniform lower bound on
the distance between the fronts. The indicator term is bounded and
converges almost everywhere after spatial averaging. The $u_j$ term
has favorable sign. The only possible loss is at most
\[
 \int\chi\eta_i' u_i\dd y
 \le C_\lambda\sup_{0\le z\le2\delta} u_i(s,h_i+z)
 \le C_\lambda\sqrt{2\delta}\,
       \|(u_i)_y(s,\cdot)\|_{L^2(-R/2,R/2)} .
\]
This tends to zero in $L^1(ds)$ by Lemma~\ref{trace}.

\medskip
\noindent\emph{The difference of weights.}
Write $h_{\min}=\min(h_1,h_2)$ and $h_{\max}=\max(h_1,h_2)$.
After summation, the atom at the larger front in \eqref{raw}
returns at most $Ae^{-s}\chi(h_{\max})$ when the fronts differ.
Together with the preceding flux, the net upper bound is
\[
 -Ae^{-s}\bigl(\chi(h_{\min})-\chi(h_{\max})\bigr)
 \le -\alpha e^{-1}\lambda|\Delta h|.
\]
For equal fronts both contributions in this bound are zero.
The estimate follows from \eqref{smallh} and $Ae^{-s}=\alpha e^s$.

Between the fronts the $G$ terms are bounded and $\chi\le e$.
Above both fronts $|G_{h_1}-G_{h_2}|=e^{-s}|\Delta h|$.
Their total cost in \eqref{raw} is therefore at most $C|\Delta h|$
with $C$ independent of $\lambda$. Increasing $\lambda_0$ absorbs
this cost into half the preceding bound. Finally, wherever
$\eta_i>0$ and $y<R$, $\chi''=\lambda^2\chi$. On $[R,2R]$ we use
$|\chi''|\le C_\lambda$ and $p_1+p_2=|w|$. Letting $\delta\downarrow0$
in \eqref{raw} proves \eqref{dissineq}.
\end{proof}

\section{The reset term and local uniqueness}\label{reset}

The error on $[R,2R]$ in \eqref{dissineq} comes from cutting off
the comparison before the reset. Diffusion can bring reset mass
back to this strip in arbitrarily short time. The positive distance
to the strip makes this contribution smooth in both the time and
the location of reinjection, even at a jump.

\begin{lemma}\label{outer}
Under the assumptions of Proposition~\ref{diss},
\begin{equation}\label{outereq}
 \sup_{R\le y\le2R}|w(t,y)|
 \le C_\lambda\int_0^t\bigl(E(s)+|\Delta h(s)|\bigr)\dd s .
\end{equation}
\end{lemma}

\begin{proof}
For $y>R/4$, all sinks are to the left of $y$ and both ramps are
linear. In the primitive of \eqref{pushed} the full sink measure
$-dm_i$ cancels its counterpart in the ramp differential, now
including every atom. The cumulative reset mass before diffusion is
\[
 \mathcal R_i(t,y)=\int_0^{m_i(t)}\ind_{\{y\ge K_i(r)\}}\dd r .
\]
Thus $dw=(Aw_{yy}+e^{-t}\Delta h)dt-d(\mathcal R_1-\mathcal R_2)$
on this half-line. Choose a smooth $0\le\rho\le1$ equal to zero on
$y\le R/4$ and one on $y\ge R/2$. Since $\rho=1$ on the support of
the reset terms, on the whole line we obtain
\begin{equation}\label{outerpde}
\begin{aligned}
 d(\rho w)={}&A(\rho w)_{yy}\dd t-d(\mathcal R_1-\mathcal R_2)\\
 &+\bigl(\rho e^{-t}\Delta h-2A\partial_y(\rho' w)+A\rho''w\bigr)\dd t .
\end{aligned}
\end{equation}

The initial value is zero. Apply the heat propagator
$P_{q(t)-q(s)}$ to the forcing terms, including atoms at $s=t$
with $P_0$ the identity. This representation follows by testing
against backward heat evolutions of compactly supported functions.
Spatial cutoffs may be removed since the difference of the ramps,
the distribution functions and the cumulative reset terms are all
bounded. The first term on the second line contributes at most
$\int_0^t|\Delta h(s)|\dd s$. For the other two, move the derivative
to the heat kernel. Both the kernel and its derivative are uniformly
bounded at distances at least $R/2$, even as the variance tends to
zero. On $[R,2R]$ the resulting bound is
\[
 C\int_0^t\!\int_{R/4}^{R/2}|w(s,y)|\dd y\dd s
 \le C_\lambda\int_0^t E(s)\dd s ,
\]
since the smaller strip lies above both fronts and $\chi$ is bounded
below there.

It remains to compare the two reset integrals. With $\Phi$ the
standard normal distribution function, each has the form
\begin{equation}\label{resets}
 \int_0^{m_i(t)} B_{t,y}(T_i(r),K_i(r))\dd r,\qquad
 B_{t,y}(s,z)=\Phi\left(\frac{y-z}{\sqrt{q(t)-q(s)}}\right)
 \quad(s<t).
\end{equation}
For $z\ge3R$, $R\le y\le2R$, set $B_{t,y}(t,z)=0$. On this region
the functions are uniformly Lipschitz in $(s,z)$ for $0\le s\le t\le
t_0$. Indeed, with $v=q(t)-q(s)$ the derivatives are bounded by
$C(v^{-1/2}+v^{-1})\exp(-R^2/(4v))$.

The zero terminal value allows us to integrate over the same labels
without incurring an error proportional to
$|\Delta m(t)|$. Put $N=\max\{m_1(t),m_2(t)\}$ and for $0\le r\le N$
define
\[
 a_i(r)=\min\{T_i(r),t\},\qquad
 k_i(r)=\int_0^r e^{a_i(z)}\dd z-c(e^{a_i(r)}-1)+De^{a_i(r)}.
\]
Up to $m_i(t)$ these arguments coincide with $T_i,K_i$. Beyond
$m_i(t)$ the time stays at $t$ and the position increases from
$K_i(m_i(t))>3R$, so the added integrand vanishes. Since
\[
 |k_1(r)-k_2(r)|\le C|a_1(r)-a_2(r)|
     +C\int_0^r|a_1(z)-a_2(z)|\dd z
\]
and $N<1$, the difference in \eqref{resets} is bounded by
$C\int_0^N|a_1-a_2|\dd r$. Finally,
\begin{equation}\label{area}
 \int_0^N|a_1-a_2|\dd r
 =\int_0^t|\Delta m(s)|\dd s
 \le C\int_0^t|\Delta h(s)|\dd s .
\end{equation}
The equality computes the area between the two graphs by horizontal
slices. For $s<t$ the sublevel sets are the intervals $[0,m_i(s)]$.
The inequality follows from \eqref{rel}. This proves \eqref{outereq}.
\end{proof}

\begin{proposition}[Local comparison]\label{local}
Suppose two admissible evolutions start from the same density and
$T_i(r)>0$ for all $r>0$. Then their clocks and collapsed measures
$\red_i$ agree on a common interval $[0,r_*]$ with $r_*>0$.
\end{proposition}

\begin{proof}
Fix $\lambda$ and $t_0$ as in Proposition~\ref{diss}. Put
\[
 X(t)=E(t)+k\lambda\int_0^t|\Delta h(s)|\dd s .
\]
By Lemma~\ref{outer} the strip term at time $s$ in \eqref{dissineq}
is bounded by $C_\lambda(\int_0^s X(v)\dd v+X(s))$.
Since $t_0\le1$, \eqref{dissineq} implies
$X(t)\le C'_\lambda\int_0^t X(s)\dd s$. Gronwall's inequality gives
$X=0$. Right continuity now gives $h_1=h_2$ on $[0,t_0)$, and
\eqref{rel} gives $m_1=m_2=m$ there.

Choose $0<t_*<t_0$ and set $r_*=m(t_*)>0$. On $[0,r_*]$ the
two clocks coincide, since
\[
 T_i(r)=\inf\{t\in[0,t_*]:m_i(t)\ge r\}.
\]
Thus the reset histories in \eqref{outerpde} coincide up to $t_*$.
The identity $E=0$ implies $V_1=V_2$ between the common front and
$R$ by spatial continuity. Below the front both vanish. In particular
$w=0$ on the supports of $\rho'$ and $\rho''$. Equation
\eqref{outerpde} is now the homogeneous heat equation with zero
initial value for $\rho w$, so $\rho w=0$ on the whole line.

It follows that $U_1=U_2$ everywhere. Undoing the common affine
change of coordinates gives equality of densities at $m(t)$ for
$0\le t\le t_*$ and, by left limits, at $m(t-)$ for $0<t\le t_*$.
Every remaining label is inside a stop with known entering density.
Formula \eqref{post} gives equality of $\red$ at all those labels.
\end{proof}

\section{Global selection}\label{global}

\begin{proof}[Proof of Theorem~\ref{select}]
Suppose first that only the collapsed measures agree initially.
For $z\ge0$ the two values of
$F_0(z)=M(0)+\int_0^z f_0(x)\dd x$ agree. Theorem~\ref{duration}
therefore gives the same initial level set, and \eqref{post}
gives the same collapsed measures on it. If its length is infinite,
this proves the first assertion. At a finite right endpoint, including
length zero, $M=0$. The two full densities there agree, and
Proposition~\ref{local} applies after a restart. We have obtained
agreement of $T$ and $\red$ on a nontrivial interval from any common
collapsed datum.

If the supremum of labels up to which $T$ and $\red$ agree were
finite, they would still agree there. Indeed, collapse is pushforward
by the continuous map $v\mapsto\min\{v,V_F\}$. Restarting at that
label extends agreement strictly farther, a contradiction. This
proves the first assertion without specifying the discharge above
threshold, extending the observation in \cite[Remark 6.2]{DPSZ}.

Now assume \eqref{rule} and equality of the full initial densities.
Where $M=0$ the densities already agree. On any stop restart at
its left endpoint, where the densities agree either by the initial
condition or because $M=0$. In the $x$ coordinate their difference
$z(r,x)=f_{1,r}(x)-f_{2,r}(x)$ satisfies, by \eqref{rule} and \eqref{zero},
\[
 \partial_r z-\partial_x z=-\kappa z,\qquad
 \kappa(r,x)=
 \begin{cases}
  \ind_{\{x<0\}}/M(r),&M(r)>0,\\
  0,&M(r)=0 .
 \end{cases}
\]
Although $1/M$ may be unbounded, the product obeys
$\|\kappa(r,\cdot)z(r,\cdot)\|_1\le2$ since each density has mass
$M(r)$ on $x<0$. In the coordinates $y=x+r$ the function
$\zeta(r,y)=z(r,y-r)$ thus has an integrable time derivative on every
finite part of the stop. By Fubini's theorem, for almost every $y$
it is absolutely continuous in $r$ and
\[
 \partial_r|\zeta(r,y)|=-\kappa(r,y-r)|\zeta(r,y)|
 \quad\text{a.e.}
\]
The integral formula for $\zeta$ gives a continuous $L^1$ representative,
whose traces agree with the original measures by narrow continuity.
Integrating in $r$ and $y$ gives
\[
 \|z(r)\|_1+\int_0^r\|\kappa(s,\cdot)z(s,\cdot)\|_1\dd s
 =\|z(0)\|_1=0 .
\]
This treats all blow-up components of the stop together.
Equations \eqref{rule} and \eqref{zero} now identify the sink measure.

Finally, every sequence $\varepsilon\downarrow0$ has a subsequence
with the convergences in \cite[(5.2)--(5.5)]{DPSZ}. On $[0,B]$
the clocks converge uniformly by the common modulus of continuity
in \cite[Theorem 2.2]{DPSZ} and the identification of $dT$.
The same theorem gives
\[
 \int_0^B S_\varepsilon(r,[V_F+L,\infty))\dd r\le C_B/L^2
 \qquad (L>0).
\]
The two end strips of width $\delta$ have combined mass at most
$2\delta$ for both the approximating and the limiting discharge
measures, since their time marginal is $dr$. Cutting off the ends
and the voltage tail therefore extends convergence on compactly
supported tests in the open strip to all of $C_b([0,B]\times\R)$.
Uniqueness identifies every subsequential limit and proves convergence
of the whole family.
\end{proof}

\medskip
\noindent\emph{The role of the discharge law.}
Even with identical full initial data the voltage densities can
differ if we omit \eqref{rule}. Take $0<D<1$, put $\beta=1-D$ and
let $f_0=\ind_{(-\beta,D)}$. Write $S_r^x$ for the image of $S_r$
in the $x$ coordinate. Set $T\equiv0$. One solution is stationary
with $f_r=f_0$ and $S_r^x=\delta_{-\beta}$. A second is given for
$0\le r\le\beta$ by
\[
 f_r=\ind_{(-\beta-r,D)}-\ind_{(-2r,-r)},\qquad S_r^x=\delta_{-2r}.
\]
Indeed, in $y=x+r$ the resets fill $(D,D+r)$ and the sinks remove
unit density on $(-r,0)$. The latter interval lies in the initial
support until $r=\beta$. At that label $f_\beta=f_0$, so we continue
with the stationary solution. Both evolutions are admissible and
have $M=\beta$ and the same collapsed measure throughout. Their full
densities differ for $0<r<\beta$. Neither discharge kernel satisfies
\eqref{rule}.

\end{document}